\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Mapping degree tables of double covers of one manifold}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\Mat}{\mathrm M}
\DeclareMathOperator{\diag}{diag}\DeclareMathOperator{\GL}{GL}
\providecommand{\tor}{\mathrm{tors}}\providecommand{\R}{\mathbb R}\providecommand{\SL}{\mathrm{SL}}

\title[Mapping degree tables of double covers]{Mapping degree tables of double covers of one manifold}
\author{Eren Ercan}
\email{eren321@gmail.com}
\subjclass[2020]{Primary 57R19; Secondary 55M25}
\keywords{mapping degrees, computable enumerability, covering spaces}
\begin{document}
\begin{abstract}
For any fixed finite set of primes, every computably enumerable set of signed nonunit
integers supported on those primes becomes the full set of nonzero mapping degrees between
two connected double covers of a closed smooth manifold. These covers are quotients of one
manifold by commuting free involutions which induce trivial actions on integral homology
and outer fundamental group. All reverse degrees vanish, and the base and covers have
self-degrees precisely zero and one.

In particular, existence of degree $2^n$ from one fixed cover to the other can be
halting-complete in $n$. For finite degree tables supported on the same primes, with common diagonal and no off-diagonal units, identities, computable enumerability and closure under composition are necessary and sufficient. Every admitted nonzero degree has a regular abelian covering representative.
\end{abstract}
\maketitle
\tableofcontents

\section{Prescribing the directed degree sets}
Let $P$ be a finite nonempty set of primes. A nonzero signed integer is supported on $P$
if all its prime divisors belong to $P$. For closed connected oriented manifolds, $D(X,Y)$
denotes the signed degrees of all continuous maps $X\to Y$.
\begin{theorem}\label{thm:pair}
For every computably enumerable subset $T$ of the signed $P$-supported integers of
absolute value at least two, there exist two connected double covers $X,Y$ of one closed
connected oriented smooth manifold $B$ with
\[
 D(X,Y)=\{0\}\cup T,\qquad D(Y,X)=\{0\},\qquad
 D(B,B)=D(X,X)=D(Y,Y)=\{0,1\}.
\]
Every member of $T$ is realized by a smooth regular cover with finite abelian deck group.
The dimension is bounded in terms of $|P|$ independently of $T$.
\end{theorem}
Thus computable enumerability is the only condition in this finite-prime, nonunit part of
the realization question for pairs of manifolds \cite{NWW}. Necessity follows by
enumerating simplicial maps and computing their degrees \cite[Appendix A]{LU}. In the
one-prime case, for any c.e. set $E$ of positive integers one can prescribe exactly the
nonzero degrees $2^n$ with $n\in E$. Taking $E$ many-one complete gives two fixed double
covers with a halting-complete degree test on powers of two. The self-degree test for each
of these manifolds requires only checking whether its input is zero or one.

Let $G$ be a finite directed graph with vertex set $V$. Parallel edges and loops are
permitted. Give each edge $e$ a c.e. set $T_e$ of signed $P$-supported integers of
absolute value at least two. A labelled path chooses a member of $T_e$ for each edge
traversal, and its product is the product of the selected integers. Empty paths have
product one. Let $A_{ij}$ be all products of directed paths from $i$ to $j$, allowing
repeated vertices, and $C$ the multiplicative monoid generated by all products of directed
cycles in the graph. It suffices to use cycles with no repeated interior vertex.
\begin{theorem}\label{thm:graph}
In dimension bounded in terms of $|P|$ and the finite graph, there exist one closed
connected oriented smooth $B$ and connected double covers $X_i\to B$, $i\in V$, such that
\[
             D(X_i,X_j)=\{0\}\cup C A_{ij},
             \qquad D(B,B)=\{0\}\cup C.
\]
In particular $D(X_i,X_i)=D(B,B)$ for every $i$. All the nonzero degrees in the formula
have smooth regular abelian covering representatives. The $X_i$ and $B$ have the same
fundamental group and the same integral homology groups, including torsion. For fixed $P$
and graph, the smooth fibre and the group can be held fixed across all choices of the
enumerable label sets.
\end{theorem}
For an acyclic graph $C=\{1\}$. The graph with a single forward edge gives
Theorem~\ref{thm:pair}, including when its label set is empty.

In fact Theorem~\ref{degree:tables} classifies all finite tables
with common diagonal and no off-diagonal units. For two vertices
and a single arrow labelled by $T$, all
positive-length paths have just one edge. The degree table, with source indexing the row
and target indexing the column, is consequently
\[
 \begin{array}{c|cc}
    D(-,-)&X&Y\\\hline
 X&\{0,1\}&\{0\}\cup T\\
 Y&\{0\}&\{0,1\}
 \end{array}
\]
Hence one may prescribe a degree $2$ in the off-diagonal entry and omit $4$. There is no
second forward edge on which to compose the map. The two covers also admit a common double
cover, so the absence of reverse degrees is a constraint on maps of the quotient manifolds.

\section{The integer matrices}
\begin{proof}[Proof of Theorem~\ref{thm:graph}]
We give the two inputs to the proof explicitly. For any c.e. subgroup
$H\le\GL_m(\Z[1/Q_0])$ with a fixed integer $Q_0\ge2$, the matrix realization and subgroup
encoding in Appendix~\ref{app:matrix} give two finitely generated rational matrix
subgroups in size $m+4$ whose intersection $\widehat H$ has the following structure. Its
first block projects onto $H$ and its two remaining two-dimensional blocks lie in
$\mathrm{SL}_2(\Z)$. For base matrices $U,V'$ of size $m$, act by the identity on the four
extra coordinates. The transfer formula reads
\begin{equation}\label{eq:transfer}
 D(M_U,M_{V'})=\{0\}\cup
 \left\{\frac{\det U}{\det V'}\det h:
        h\in H,\ (V')^{-1}hU\in\Mat_m(\Z)\right\}.
\end{equation}
Indeed any lift of $h$ to $\widehat H$ remains integral on the extra coordinates and has
determinant $\det h$. The theorem realizes each allowed degree by a regular abelian
covering. All covers here are induced from the time torus; $M_U\to M_I$ has $|\det U|$
sheets.

We also use the integer matrices constructed in Appendix~\ref{app:words}, in the following
labelled version. For each pair $(e,s)$ with $s\in T_e$, use a positive generator
$a_{e,s}$, represented by an integral matrix of determinant $s$, invertible over the
localization at $P$. For any word in these generators and inverses whose matrix is
integral, \emph{each individual generator has nonnegative exponent sum}. Conversely every
positive product is integral. These assertions also hold when two different edges carry
the same signed integer.

Here are the details of the latter distinction. For large integers let $n=\max_{p\in
P}v_p(s)$ and assign the first prime attaining this maximum. Encode the finite edge index,
the sign and the valuation tuple in the prefix-free binary code of Lemma~\ref{lem:words}
by prepending a fixed-length edge code. Its length is still $O_{P,G}(\log(n+2))$. Padding
between the code and its reversal yields the required weight $n$ for all sufficiently
large $n$.

The $p$-adic two-dimensional block assigned to that prime, together with the free-word
cancellation lemma, forces all exponent sums for its labelled symbols to be nonnegative.
The common scalar block contributes $s/p^n$ so the determinant is signed $s$. For the
remaining finitely many potential pairs give each its own scalar block, acting as
multiplication by $s$. Integrality forces its exponent sum to be nonnegative since
$|s|\ge2$. All dimensions can be fixed from the number of primes and the graph before the
sets $T_e$ are enumerated.

Let $(\delta_v)_{v\in V}$ be the usual basis of $\Z^V$. For an edge $e:u\to v$ write
$\partial e=\delta_v-\delta_u$. Adjoin $|V|$ more scalar coordinates. The generator for
$(e,s)$ acts on these by the diagonal matrix having at coordinate $w$ the entry
$2^{(\partial e)_w}$. Its determinant on these coordinates is one. The complete matrices
need only be rational here, since a negative exponent may occur. They generate a c.e.
subgroup $H$ of matrices over the localization at $P\cup\{2\}$. Let $U_i$ be the identity
on all coordinates except the additional one for vertex $i$, on which it acts by $2$. In
\eqref{eq:transfer} use $B=M_I$ and $X_i=M_{U_i}$. These are connected double covers as
asserted.

Write $n_{e,s}$ for the exponent sum of generator $(e,s)$ in a representative word for
$h\in H$ and $n_e=\sum_{s\in T_e}n_{e,s}$. Only finitely many terms occur. Since $U_i,U_j$
affect only the vertex coordinates, integrality of $U_j^{-1}hU_i$ forces each
$n_{e,s}\ge0$ by the coding just proved. On the vertex coordinates its entries are
integral precisely when every component of
\[
                      \sum_e n_e\partial e+\delta_i-\delta_j
\]
is nonnegative. Their sum is zero, so the condition is the equality
\begin{equation}\label{eq:flow}
                        \sum_e n_e\partial e=\delta_j-\delta_i .
\end{equation}
The output degree is $\prod_{e,s}s^{n_{e,s}}$, since $\det U_i=\det U_j$.

Make $n_{e,s}$ copies of each labelled edge. For $i\ne j$ add
one auxiliary edge $j\to i$. Equation~\eqref{eq:flow} balances
every vertex. Following edges to the first repeated vertex and
deleting the resulting cycle exhausts a finite balanced multigraph.
Removing the auxiliary edge from its cycle leaves a path $i\to j$.
For $i=j$ and for $B$ only cycles are needed.

Conversely a labelled path and any finite collection of cycles give
nonnegative exponents satisfying \eqref{eq:flow}. Their positive
product is integral on the arithmetic blocks and, by the flow
identity, on the changed vertex lattice. Formula~\eqref{eq:transfer}
therefore realizes the product of their labels.

To check the group and homology assertion, use the fixed bundle construction in
Appendix~\ref{app:matrix}. The changes $U_i$ precompose the section maps by integral torus
maps, so van Kampen still identifies the fundamental group with the same product of the
fibre group and the time lattice. The fibrewise pinch maps still split integral cohomology
restriction to the fibre. Taking cup products with the free cohomology of the base torus
gives the additive tensor product with cohomology of the common fibre, including torsion,
as proved at the end of the matrix appendix.
\end{proof}

\section{Consequences for domination and prescribed self-degrees}
\begin{corollary}\label{cor:poset}
Every finite poset is the restriction of the nonzero-degree domination relation to
connected double covers of a single strongly chiral inflexible manifold. Every cover in
the family has self-degree set $\{0,1\}$ and has the same fundamental group and integral
homology as the base.
\end{corollary}
\begin{proof}
Orient the Hasse diagram upwards and give each edge the singleton label set $\{2\}$. The
graph has no cycles. Thus nonzero degree is equivalent to reachability, and all
self-degree sets are $\{0,1\}$. In particular distinct vertices correspond to different
unoriented homotopy types.
\end{proof}
\begin{corollary}\label{cor:ideal}
Fix a c.e. $P$-supported multiplicative monoid $S$ of signed nonzero integers and a c.e.
subset $T$ of signed $P$-supported nonunits satisfying $ST\subseteq T$. There are double
covers $X,Y$ of a common base $B$ with $D(X,X)=D(Y,Y)=D(B,B)=\{0\}\cup S$,
$D(X,Y)=\{0\}\cup T$ and $D(Y,X)=\{0\}$.
\end{corollary}
\begin{proof}
Put a loop at the first vertex with labels all nonunits of $S$, and a single forward edge
with labels $T$. If $-1\notin S$ this gives the conclusion directly since $ST=T$. If
$-1\in S$, include an additional separate coordinate on which a standalone generator acts
by $-1$, acting trivially on all other coordinates. It changes the sign freely without
affecting any flow. The enlarged cycle monoid is $S$, and $T$ is closed under sign by
hypothesis.
\end{proof}
\begin{theorem}\label{degree:tables}
Let $S_{ij}$ be a finite square array of sets of nonzero signed
$P$-supported integers with a common diagonal $S$ and with no units
off the diagonal. It is the array of nonzero degree sets between
connected double covers of one closed connected oriented smooth
manifold if and only if
\[
  1\in S,\qquad S_{ij}\text{ is computably enumerable},\qquad
  S_{ij} S_{jk}\subseteq S_{ik}\quad\text{for all }i,j,k .
\]
The base can have nonzero self-degree set $S$. Every prescribed
degree has a smooth regular abelian covering representative.
\end{theorem}
\begin{proof}
Necessity follows from identities, enumeration of simplicial maps
and composition. For sufficiency put an edge $i\to j$ labelled by
$S_{ij}$ for $i\ne j$, and at each vertex a loop labelled by the
nonunits of $S$. Each nonempty path product belongs to its prescribed
entry, so cycle products belong to $S$. Conversely the single edges
and empty paths already give every required value except possibly
$-1$ on the diagonal. If $-1\in S$, every entry is closed under
negation. Add the independent sign coordinate of
Corollary~\ref{cor:ideal}. It preserves all vertex conditions and
completes the diagonal. Theorem~\ref{thm:graph} gives the result.
\end{proof}
\begin{corollary}\label{cor:cube}
There is a smooth free action of $(\Z/2)^V$ on one connected closed manifold $Z$ for which
the $X_i$ are coordinate quotients and $B$ is the full quotient. Every element acts
trivially on integral homology and by the identity in $\mathrm{Out}(\pi_1 Z)$. All
coordinate quotients have self-degree set $\{0\}\cup C$.

More precisely, let $X_I$ be the intermediate cover of $B$ with time coordinates doubled
exactly on $I\subseteq V$. Then $X_\varnothing=B$, $X_V=Z$. If $|I|<|J|$ every degree from
$X_I$ to $X_J$ vanishes. For $|I|\ge |J|$ the nonzero degrees are
\[
                   2^{|I|-|J|} C\, A_{I,J},
\]
where $A_{I,J}$ consists of products of labels on $|I|$ directed paths, one starting at
each vertex of $I$, whose endpoints cover $J$ with multiplicity at least one at each
vertex. Empty paths are allowed. In particular the two covers in Theorem~\ref{thm:pair}
are quotients of one strongly chiral inflexible manifold by two commuting free involutions
which act trivially on homology and outer fundamental group.
\end{corollary}
\begin{proof}
The time sublattice for $Z$ has quotient $(\Z/2)^V$. The subgroup of deck translations on
coordinates in $V\setminus I$ has quotient $X_I$. For the two marked lattices $I,J$ the
vertex-block integrality test becomes
\[
          r=\sum_e n_e\partial e+\mathbf 1_I-\mathbf 1_J\ \ge 0 .
\]
The sum of the entries of $r$ is $|I|-|J|$. For $r\ge0$, add a source with one outgoing
edge to each vertex of $I$ and a sink receiving $(\mathbf 1_J+r)_v$ edges from $v$. The
resulting integral flow decomposes into source-to-sink paths and cycles, giving exactly
the stated products. Taking $I=J$ gives only the cycle monoid by balance.

Deck maps act on $\pi_1 Z$ by conjugation by lifts in $\pi_1 B$, which may be chosen in
its central time lattice. They preserve the cohomology classes obtained by pulling back
the fibrewise pinch classes on $B$; they also preserve the pullbacks from the time torus
of $Z$, since their actions on that torus are translations. These classes generate
integral cohomology additively under products by the preceding cohomology calculation. The
maps preserve orientation, so integral Poincar\'e duality gives the claim on homology.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[Different self-degree monoids]\label{q:diagonals}
Suppose the sets $S_{ij}$ of Theorem~\ref{degree:tables} satisfy
all its conditions except that the monoids $S_{ii}$ may differ,
each containing $1$. Do they still occur as the nonzero degree
sets of connected double covers of a common closed oriented
manifold? The flow argument puts every cycle into every diagonal.
Can one retain the products of cycles based at a vertex while
excluding cycles confined to another part of the graph?
\end{question}

\appendix
\section{From rational matrices to mapping degrees}\label{app:matrix}
For equally dimensional closed connected oriented manifolds, write $D(M,N)$ for the signed
degrees of continuous maps $M\to N$. Fix $k\ge1$, put $b(k)=4\lceil(2k+4)/4\rceil$, and
use column vectors for $\Z^k$. A nonsingular integral matrix need only be invertible over
$\Q$.
\begin{theorem}\label{thm:matrix}
Let $H=\bigcap_{j=1}^s H_j$, where $s\ge1$ and each $H_j\le\GL_k(\Q)$ is finitely
generated. There is a closed connected oriented smooth manifold $M$ of dimension $b(k)+k$,
fibred over $T^k=\R^k/\Z^k$, whose projection identifies $H_1(M;\Z)/\tor$ with $\Z^k$. In
the induced coordinates, the endomorphisms on this group arising from maps of nonzero
degree are exactly
\[
                    H\cap\Mat_k(\Z).
\]
The degree of each such map equals the determinant of its action. Every listed matrix
occurs by a smooth regular self-cover with deck group $\Z^k/K\Z^k$, where $K$ is its
matrix.

More generally let $M_U$ be the pullback of $M$ by the time-torus cover induced by any
nonsingular integral $U$, orienting its base by the domain coordinates. Between $M_U$ and
$M_V$, the possible free-abelianization actions of maps of nonzero degree are precisely
\begin{equation}\label{eq:inter}
 K\in\Mat_k(\Z),\qquad \det K\ne0,\qquad VKU^{-1}\in H .
\end{equation}
Each has signed degree $\det K$ and a smooth regular abelian covering representative.
\end{theorem}
\begin{theorem}\label{thm:ce}
Let $S$ be a computably enumerable subgroup of a finitely generated group
$G_0\le\GL_k(\Q)$. One closed connected oriented smooth manifold, of dimension
$b(k+4)+k+4$, has
\[
 D(M,M)=\{0\}\cup\{\det A:A\in S\cap\Mat_k(\Z)\}.
\]
Its nonzero-degree maps induce block diagonal matrices on the free abelianization. Their
first $k$ coordinates realize exactly $S\cap\Mat_k(\Z)$, their remaining four coordinates
have determinant one, and each realized full action has an abelian covering representative.
\end{theorem}
\subsection*{Proof of Theorem~\ref{thm:matrix}}
\noindent\emph{Marked lattices.}
Choose an integer $P\ge2$ clearing all denominators of a finite list of generators of all
$H_j$ and their inverses. Fix a prime $q\nmid P$. For each $j$ form two groups, with $D=P$
and $D=Pq$ respectively,
\[
 J_{j,D}=\Z[1/D]^k\rtimes(\Z\times F_{r_j}).
\]
The $\Z$ generator acts by $D I_k$, and the free generators of $F_{r_j}$ act by the chosen
matrices generating $H_j$. Let $\theta_{j,D}:\Z^k\hookrightarrow J_{j,D}$ be the ordinary
lattice of translations. Conjugation on translations is precisely the given linear action
of the semidirect product. In particular the actions on the rational span available by
conjugation are
\[
                  D^{\Z}H_j.
\]
Each of these actions is defined on all translations, even for a word with nonintegral
intermediate matrices. The simultaneous intersection of all these matrix groups is $H$.
Indeed every matrix in $P^{\Z}H_j$ has determinant a $q$-adic unit, since the generating
matrices and their inverses are integral at $q$. For $(Pq)^t h$ with $h\in H_j$ this
determinant has $q$-adic valuation $kt$. Thus a matrix passing both tests has $t=0$ in the
second expression.

Each $J_{j,D}$ has a finite classifying space of dimension at most $k+2$. The mapping
torus of multiplication by $D$ on $T^k$ has group $\Z[1/D]^k\rtimes\Z$ (choose the sign of
the stable letter accordingly). Its infinite cyclic cover is the bi-infinite mapping
telescope of this torus map. Every sphere of dimension $i\ge2$ in the telescope lies in a
finite segment, which retracts onto a torus; hence its higher homotopy groups vanish.

Each matrix from the free group induces an automorphism of this semidirect product fixing
the stable letter. The associated homotopy equivalence of the finite classifying space
gives a mapping cylinder for one loop of a bouquet. The resulting graph of spaces has the
required fundamental group. Its universal cover is a tree of contractible vertex and edge
spaces, hence is contractible. This proves the bound.

Let $J$ be the free product of these $2s$ groups, with all copies distinct. Its finite
classifying space also satisfies the dimension bound. Use the explicit embedding of
Bridson and Short \cite[Theorem A]{BS} to embed $J$ into a finitely presented group
$\Gamma$ that is complete and Hopfian, has finite abelianization and admits a finite
classifying space of dimension at most $k+2$. We record the conjugacy property needed
here. In the preliminary steps of that construction $J$ is a free factor of the enlarged
vertex group. At the final step the new group is
\[
                   A_1*_{F_1} J' *_{F_2} A_2 ,
\]
with each edge group malnormal in its exterior vertex $A_i$. If $g$ conjugates a
nontrivial subgroup of the central vertex group into that vertex group, it belongs to the
central vertex group. Indeed the subgroup fixes both central vertices in the Bass--Serre
tree, hence the path between them. A path between distinct central vertices contains two
distinct edges at an exterior vertex. Their stabilizers intersect trivially by
malnormality.

Free factors also satisfy malnormality, so this property descends to the original $J$ and
each $J_{j,D}$. In particular no nontrivial subgroup of one marked translation group can
be conjugated into another. A conjugator between nontrivial subgroups in the same marked
factor lies in it. This proves the needed statement for simultaneous conjugacy of a tuple.

For clarity, the two exterior groups in the Hopfian construction in \cite[proof of Theorem
A]{BS} may be chosen with property FA, generate $\Gamma$, and have nontrivial common
subgroup. In a free splitting they each fix a vertex, and the common subgroup forces their
fixed vertices to agree. Thus $\Gamma$ is freely indecomposable. Their finitely generated
abelianizations are finite by FA and generate the abelianization of $\Gamma$. The amalgam
above gives a nontrivial splitting of $\Gamma$ over a free subgroup.

\subsection*{The manifold and the module of a lifted section}
Put $b=b(k)$. Realize a finite simplicial model of the classifying space of $\Gamma$ of
dimension at most $k+2$ in $\R^{b+1}$ by general position; one can use a simplicial model
up to homotopy of the same dimension by replacing the finite cell attachments with
simplicial mapping cylinders. Let $B_0^b$ be the smoothed boundary of a regular
neighbourhood $N$ (see \cite{Hirsch}). In its handle decomposition $N$ has handles up to
index $k+2$.

Thus the relative dual handles for $(N,B_0)$ have indices at least $b-k-1\ge k+3$. In
particular $\pi_1B_0=\Gamma$ and $B_0\to K(\Gamma,1)$ induces isomorphisms through degree
$k+1$. Removing an open $b$-ball leaves this range unchanged. Hence maps from $T^k$ to the
punctured $B_0$ are classified, up to free homotopy, by conjugacy of their induced
homomorphisms: representatives and the homotopies between them lift by cellular
obstruction theory in dimensions $k$ and $k+1$.

Let $Q$ be the product of $b/4$ copies of a fake projective plane. This is an oriented
closed aspherical $b$-manifold of positive simplicial volume by the product inequality and
negative sectional curvature of each factor. Its group $L$ is centreless and Hopfian,
being a product of finitely generated residually finite centreless linear groups, and
$b_1(Q)=0$. Its signature is nonzero, by multiplicativity and the definite one-dimensional
intersection form of a fake plane.

Each automorphism of $L$ therefore preserves $[Q]$, as it is realized on $Q$ by a homotopy
equivalence. The group cannot split nontrivially over a free group: in a reduced amalgam
the vertex groups have infinite index, so their $H_b$ vanish by passage to the noncompact
aspherical covers; for an HNN extension the exponent homomorphism gives the same
infinite-index assertion. The edge group has $H_{b-1}=0$. The Bass--Serre sequence would
force $H_b(L)=0$.

Set $B=B_0\#Q$ and $G=\Gamma*L$. As the two factors are freely indecomposable and have
different splitting properties, the Grushko theorem makes each conjugacy class of factors
characteristic. The group $G$ is centreless, has finite abelianization and is Hopfian by
Dey--Neumann \cite{DN}. Thus any surjective endomorphism of $\Delta=G\times\Z^k$ induces
an automorphism on the centreless quotient $G$, and splits as an automorphism of $G$ and
one of the central $\Z^k$. Here $\operatorname{Hom}(G,\Z)=0$ removes the possible
off-diagonal term.

For each index $i=(j,D)$ represent $\theta_i$ by a smooth map $s_i:T^k\to
B_0\setminus\operatorname{int}D^b$. Arrange that the sections $t\mapsto(s_i(t),t)$ in
$B\times T^k$ are disjoint: equality of two values at a common $t$ has codimension $b>k$.
The vertical normal bundle is $s_i^*TB_0$. Fix a stable trivialization of $TB_0$,
available from the regular-neighbourhood construction in Euclidean space. It specifies one
homotopy class of ordinary framings on every such section and throughout every homotopy
used below.

Indeed the inclusion $\mathrm{SO}(b)\to\mathrm{SO}$ is an isomorphism on homotopy groups
through degree $b-2$ and a surjection one degree higher; the source dimensions $k,k+1$ lie
in this stable range. This also gives compatibility with pullback.

Write $P_0=S^2\times S^{b-2}$, with $P_0^\circ$ the complement of an open ball. Along each
section replace its family of framed vertical disks by $P_0^\circ\times T^k$. The boundary
clutching in the vertical direction is the one for the oriented connected sum. The
resulting smooth bundle $M\to T^k$ has fibre $B\#(\#_{i} P_0)$. For nonsingular integral
$U$ its pullback $M_U$ has sections represented by $s_i(Ut)$.

Its fundamental group is $\Delta$, by general position for the complement and van Kampen
along $S^{b-1}\times T^k$. A map $\rho_U:M_U\to Q$ pinches the inserted pieces into their
disk tubes and pinches $B_0$ out of $B$. On the fundamental group it is the projection
$\Delta\to L$. It takes an oriented fibre class $F_U$ to $[Q]$ with degree one. The class
$F_U$ is primitive since $[Q]$ is primitive, and its singular $\ell^1$ seminorm is
positive and finite.

For all $U$ these seminorms agree. Under the pullback cover $M_U\to M$ the oriented fibre
pushes forward to $F_I$, and the transfer sends $F_I$ to $|\det U| F_U$ by summing its
lifted fibres. Apply the norm bounds for pushforward and transfer in the two directions.

Put $V_0=H_2(\widetilde B;\Q)$. The second homology of the universal cover is the
following $\Delta$-module:
\begin{equation}\label{eq:module}
 H_2(\widetilde M_U;\Q)=V_0\oplus\bigoplus_i
          \Q[\Delta/L_{i,U}],\qquad
 L_{i,U}=\{(\theta_i(Uv),v):v\in\Z^k\}.
\end{equation}
The displayed permutation modules consist of finite formal sums of cosets. Indeed the
graph groups inject through the time projection. Upstairs, the interfaces are copies of
$S^{b-1}\times\R^k$, with zero first and second homology. The removed pieces are
contractible, and the inserted copies of $P_0^\circ\times\R^k$ have $H_2=\Q$ since
$b\ge8$. Equivariant Mayer--Vietoris gives \eqref{eq:module}, the isotropy acting
trivially by translation on the time coordinate of each product piece. All central time
translations act trivially on $V_0$. Each nonzero such translation has only infinite
orbits on each coset set, since $\theta_i U$ is injective.

\subsection*{Necessity and realization of the matrix action}
Let $f:M_U\to M_V$ have nonzero degree $d$, with $K$ its action on the free abelianization
in the given coordinates. The top class of the base torus is the product of its $k$
degree-one classes. The projection formula therefore gives
\[
                         (\det K) f_*F_U=d F_V .
\]
Since $F_V$ is primitive, $d/\det K$ is a nonzero integer, and the common positive fibre
seminorm forces its absolute value to be one. The map lifts to the cover of its target for
the central lattice $K\Z^k$, of index $|\det K|$, with degree of absolute value one. Such
a lift induces a surjection on fundamental groups: its image cover must be finite by top
homology, and its index divides one. Both source and lifted target groups are isomorphic
to $\Delta$.

Hopficity and the splitting above show that the original group map in normalized
coordinates has the form $(\alpha,K)$ for an automorphism $\alpha$ of $G$. By Grushko and
completeness of $\Gamma$, its restriction to $\Gamma$ agrees with conjugation in $G$. On
quotienting out that factor and the time group its induced automorphism of $L$ preserves
$[Q]$. By asphericity, $\rho_Vf$ is homotopic to $h\rho_U$ with $h:Q\to Q$ the
automorphism's realizing equivalence. Applying this identity to the fibre class yields
$d=\det K$, with sign.

The induced map of universal covers is proper and has degree $\pm1$. Indeed it is the
pullback of the degree-one-in-absolute-value lift under a target universal cover, since
the lift induces an isomorphism on fundamental groups. Properness follows by expressing
the pullback over the compact domain, and local degrees at a regular value agree before
and after lifting. Compactly supported Poincar\'e duality and the projection formula then
make its map on ordinary $H_2(-;\Q)$ surjective. This map is equivariant for $(\alpha,K)$
in the original target coordinates.

Fix a target permutation summand for index $i$. Projection of the surjection to this
summand kills $V_0$, because $K\Z^k$ contains nonzero time vectors, which have no finite
orbits there. Hence some source coset vector from a summand indexed by $i'$ maps to a
nonzero finite sum. Conjugating the stabilizers to account for the chosen source and
target cosets, its finite support gives a finite-index sublattice $E\subseteq\Z^k$ and a
single $g\in G$ such that
\[
              \alpha(\theta_{i'}(Uv))=g\theta_i(VKv)g^{-1}
                        \qquad (v\in E).
\]
Indeed the stabilizer of one member of the support has finite index, and comparison of
time coordinates gives $Kv$ on the right. The inner restriction of $\alpha$ removes it
from the expression after changing $g$. Malnormality of the free factors, including at the
two exterior vertices of the displayed amalgam, forces $i'=i$ and gives the simultaneous
conjugation in $J_i$. Comparing linear transformations of the full-rank rational vector
space shows $VKU^{-1}\in D^\Z H_j$ (inverting the conjugator if necessary). This holds for
every target summand, so the two choices of $D$ force $VKU^{-1}\in H$.

Conversely if \eqref{eq:inter} holds, conjugation in each $J_i$ identifies the two full
homomorphisms $\theta_i U$ and $\theta_i VK$, including when the intermediate rational
matrices had denominators. The associated sections in the pullback coordinate model
$M_{VK}$ and those defining $M_U$ are homotopic in the punctured $B_0$. Perturb the
simultaneous homotopies relative to the ends so no two section values coincide at a common
space-time parameter: the codimension of each coincidence is $b>k+1$.

They give an isotopy through disjoint graphs. Our fixed stable frame yields a homotopy of
their vertical tube framings. Extending a velocity field along each family of disjoint
tubes by a cutoff gives a fibrewise isotopy extension. Consequently $M_U$ and $M_{VK}$ are
fibrewise diffeomorphic over the identity with fibre orientation preserved. Compose with
the pullback covering $M_{VK}\to M_V$ over the time-torus map $K$. Its signed degree is
$\det K$, it induces precisely $K$, and the deck group is $\Z^k/K\Z^k$. This proves
Theorem~\ref{thm:matrix}.

\subsection*{Proof of Theorem~\ref{thm:ce}}
\noindent\emph{Encoding the subgroup.}
Write $G_0=\langle A_1,\ldots,A_m\rangle$. This rational matrix group admits a recursive
presentation on these generators: enumerate the words that multiply to the identity. For
any computably enumerable $S\le G_0$, the inverse image of $S$ in the free group $F_m$ is
computably enumerable by multiplying words and comparing to the enumerated matrices. Form
the recursively presented HNN extension
\[
                 J=\langle G_0,t\mid t^{-1}xt=x\ (x\in S)\rangle .
\]
Britton's lemma gives $S=\{x\in G_0:xt=tx\text{ in }J\}$. Higman's embedding theorem
\cite{Hig} places $J$ inside a finitely presented group $L=F_r/\langle\!\langle
R\rangle\!\rangle$, with $R$ finite. Choose free words $a_i,c$ lifting the images of
$A_i,t$. The fibre product
\[
                 P_L=\{(u,v)\in F_r^2:\bar u=\bar v\text{ in }L\}
\]
is finitely generated by the pairs $(x,x)$ for basis elements $x$ and $(1,r')$ for $r'\in
R$: diagonal conjugates generate the normal closure in the second coordinate. This is
Mihailova's construction \cite{Mih}. Fix a faithful representation
$\sigma:F_r\hookrightarrow\SL_2(\Z)$, for instance via conjugates of one free generator by
distinct powers of the other in Sanov's free subgroup.

In $\GL_{k+4}(\Q)$ take the following two finitely generated block diagonal subgroups:
\[
 \begin{split}
 H_1&=\langle\diag(A_i,\sigma(a_i),\sigma(c^{-1}a_ic)):1\le i\le m\rangle,\\
 H_2&=\{\diag(A,\sigma(u),\sigma(v)):A\in G_0,\ (u,v)\in P_L\}.
 \end{split}
\]
A word $w$ in the displayed generators of $H_1$ belongs to $H_2$ precisely when $w(A_i)$
commutes with $t$ in $L$, which by the embedding is equivalent to $w(A_i)\in S$. Thus the
projection of $H_1\cap H_2$ onto the first block is exactly $S$. Both auxiliary blocks are
always integral and unimodular. Consequently integrality and determinant of a full matrix
are precisely integrality and determinant of its first block. Theorem~\ref{thm:matrix} in
size $k+4$ proves Theorem~\ref{thm:ce}.

One may take $G_0=\GL_k(\Z[1/P])$ for fixed $P$. This group is finitely generated:
elementary row reduction over the localization of $\Z$ expresses it in elementary matrices
and diagonal units. Integer elementary matrices, row permutations, a sign, and diagonal
copies of the finitely many inverted primes and their inverses suffice. Conjugating an
integer elementary matrix by these diagonal matrices puts arbitrary powers of the inverted
primes in its denominators. In particular the theorem applies without a prescribed list of
generators for the enumerable subgroup itself.
\subsection*{Fibre classes in integral cohomology}
The covers have the integral homology of the product of their common fibre $Y$ with the
time torus $T^r$, where $r$ is the size of the full matrices. Fibrewise pinch maps to $B$
and each $P_0$ restrict to the connected-sum collapse maps on $Y=B\# (\#_i P_0)$. For the
map to a selected $P_0$, send the complement into the capping disk using a collar and keep
the selected punctured piece. Pullbacks of the collapses from these factors split the
cohomology restriction to the fibre, as a homomorphism of abelian groups: use the
direct-sum decomposition in intermediate degrees, and the $B$ factor in degrees zero and
$b$.

In particular monodromy fixes the cohomology of the fibre integrally. The cohomology
spectral sequence over $T^r$ then has $E_2=H^*(T^r;\Z)\otimes H^*(Y;\Z)$, as the torus has
free integral homology. All generators from the fibre extend and the base classes pull
back, so the spectral sequence collapses. Cupping base classes with the chosen homomorphic
lifts of fibre classes gives a homomorphism inducing an isomorphism on every associated
graded group. The filtration is finite, which proves the additive isomorphism, including
its torsion. Integral Poincar\'e duality gives the homology assertion.
\section{Why inverse letters prevent integrality}\label{app:words}
\begin{lemma}\label{lem:letters}
Given a prime $p$ and a finite alphabet of size $a$, one can choose a common integer $L$
sufficiently large and give each letter either weight $L$ or weight $L+1$, in any desired
assignment. There are matrices $A_i\in M_2(\Z)\cap\GL_2(\Z[1/p])$ of determinant
$p^{\ell_i}$ for the letter weights $\ell_i$, such that the $A_i$ freely generate a group.
An element in that group is an integral matrix exactly when its reduced word contains only
positive letters, including the empty word.
\end{lemma}
\begin{proof}
Index the letters by $i=1,\ldots,a$, set $x_i=pi$, and put
\[
 U_i=\begin{pmatrix}1&x_i\\x_i&1+x_i^2\end{pmatrix},\qquad
 A_i=U_i\begin{pmatrix}p^{\ell_i}&0\\0&1\end{pmatrix}U_i^{-1}.
\]
Use the Bruhat--Tits tree of homothety classes of lattices in $\Q_p^2$, with base vertex
$o=[\Z_p^2]$ \cite{Serre}. If $g$ has elementary divisor exponents $b_1\le b_2$, then
$d(o,go)=b_2-b_1$ and $v_p(\det g)=b_1+b_2$. Hence $g$ is integral at $p$ exactly when its
displacement is at most the determinant valuation. These matrices and their inverses are
integral away from $p$.

The positive and negative steps for generator $i$ have length $\ell_i$ and start towards
its second and first column lines in $U_i$, respectively. Indeed their primitive lattice
representatives at depth $j\le\ell_i$ have the form $\Z_p v+p^j\Z_p^2$, where $v$ is the
appropriate column of $U_i$. The first-column lines all reduce to $(1,0)$ modulo $p$ and
the second-column lines to $(0,1)$. Within either set the lines are distinct. In the
second set this follows from
\[
 x_i(1+x_j^2)-x_j(1+x_i^2)=(x_i-x_j)(1-x_ix_j).
\]
For distinct indices the intersection of two initial ray segments of the same kind
therefore has length at most $c=\max_{i\ne j}v_p(x_i-x_j)$, taking $c=0$ for one letter.
Any $L>2c$ suffices.

Follow the path of successive partial products of a freely reduced word. At a turn between
equally signed letters the preceding incoming path, translated back and reversed, starts
in the opposite residue direction from the outgoing one. No edge cancels. At a turn
between opposite signs the indices differ, so at most $c$ edges cancel from either side.
Every original step has length greater than $2c$. Consequently trimming at every turn
leaves part of each step, and the resulting reduced path is the geodesic in the tree.

In particular each nonempty reduced word moves $o$, proving freeness. If $m$ letters have
negative sign, there are at most $2m$ turns with cancellation. Write $C$ for the sum of
the numbers of edges cancelled on one side of those turns. The displacement is
$\sum\ell_i-2C$, with multiplicities, while the determinant valuation is
$\sum\ell_i-2\sum_{\rm negative}\ell_i$. For $m>0$ we have $C\le2mc<\sum_{\rm
negative}\ell_i$. Thus the lattice test for integrality fails. Positive words are products
of integral matrices.
\end{proof}

\begin{lemma}\label{lem:words}
Let $P=\{p_1,\ldots,p_t\}\ne\varnothing$. Fix a total order on $P$. To each signed
$P$-supported integer $s$ with $\max_{p\in P}v_p(s)=n$ sufficiently large, assign a word
$w_s$ of weight $n$ over a fixed finite alphabet of weights $L,L+1$. This can be done
effectively so that, for any subset of these words, the subgroup they generate in the free
group meets the positive word monoid exactly in the positive monoid they generate. They
freely generate that subgroup. The threshold and alphabet may be chosen uniformly over the
signed integers in question.
\end{lemma}
\begin{proof}
Encode the sign and the ordered tuple $(v_{p_i}(s))$ by a binary prefix-free string $u_s$.
For instance use one sign bit and, for each $v$, write the binary expansion of $v+1$
preceded by its length in unary with a terminating zero. With fixed $t$, the strings have
length $O_t(\log(n+2))$. Full strings are prefix-free because the parser reads precisely
$t$ integers and one sign. Use five letters: the two binary letters, a separator $C$, and
two padding letters $D,E$. Give $E$ weight $L+1$ and all others weight $L$. Put
\[
       w_s=u_s\ C\ b_s\ C\ \operatorname{rev}(u_s).
\]
Choose $b_s$ over $D,E$ to make the total weight exactly $n$. The remaining weight is
$n-2L(|u_s|+1)$. It exceeds $L(L-1)$ for all sufficiently large $n$ uniformly. Every
integer $m\ge L(L-1)$ is a nonnegative combination of $L$ and $L+1$: writing $m=qL+r$,
$0\le r<L$, take $r$ copies of $L+1$ and $q-r$ copies of $L$.

In a reduced word on the $w_s^{\pm1}$, adjacent, oppositely signed, distinct symbols can
only cancel along their common prefix or common suffix, before either central separator is
reached. This follows from prefix-freeness of the $u_s$ and suffix-freeness of their
reversals. Equal signs give no cancellation. Trimming simultaneously at the two ends of
each symbol leaves its two separators, so no later cancellation can remove the middle of a
symbol. Every inverse symbol leaves a negative letter in the reduced ambient word. This
proves both assertions, and the same argument applies to every sublist.
\end{proof}

To incorporate edge labels, prepend a fixed-length edge code before the sign bit.
Prefix-freeness is preserved, and the added bounded length changes only the threshold for
the padding. Distinct labels with the same integer are distinct symbols. For a large
labelled integer $s$, use its codeword in the block for the first prime attaining $n=\max
v_p(s)$ and put $s/p^n$ in a common scalar block. Small labelled integers of absolute
value greater than one each receive a private scalar block.

Projecting an integral word to each prime block deletes other generators.
Lemmas~\ref{lem:letters} and \ref{lem:words} show the resulting reduced word is positive,
so each generator in that block has nonnegative exponent sum. Integrality on each small
scalar block gives that assertion for the remaining generators. Each original positive
generator is integral, has determinant $s$, and is invertible away from the prescribed
primes.

\par\Needspace{8\baselineskip}
\begin{question}[Unbounded prime support]\label{q:primes}
Given any computably enumerable set $A$ of positive primes,
can two connected double covers $X,Y$ of a single closed connected
oriented smooth manifold $B$ have
\[
 D(X,Y)=\{0\}\cup A,\qquad D(Y,X)=\{0\},\qquad
 D(X,X)=D(Y,Y)=D(B,B)=\{0,1\}?
\]
Here arbitrary continuous maps may realize the degrees.
Determinants in a finitely generated rational matrix group use
only finitely many primes, even when the subgroup tested is
merely enumerable.
\end{question}


\begin{thebibliography}{99}
\raggedright
\bibitem{NWW} C. Neofytidis, S. Wang and Z. Wang, \href{https://doi.org/10.1112/blms.12813}{Realising sets of integers as mapping degree sets}, Bull. Lond. Math. Soc. 55 (2023), 1700--1717.
\bibitem{LU} C. L\"oh and M. Uschold, \href{https://arxiv.org/abs/2202.03159}{$L^2$-Betti numbers and computability of reals}, Appendix A, Proposition A.1.
\bibitem{BS} M. R. Bridson and H. Short, \href{https://doi.org/10.1017/S0004972723001442}{Complete embeddings of groups}, Bull. Aust. Math. Soc. 110 (2024), 136--144.
\bibitem{DN} I. M. S. Dey and H. Neumann, \href{https://doi.org/10.1007/BF01109851}{The Hopf property of free products}, Math. Z. 117 (1970), 325--339.
\bibitem{Hirsch} M. W. Hirsch, \href{https://escholarship.org/uc/item/5qb4936m}{Smooth regular neighborhoods}, Ann. of Math. 76 (1962), 524--530.
\bibitem{Hig} G. Higman, \href{https://doi.org/10.1098/rspa.1961.0132}{Subgroups of finitely presented groups}, Proc. Roy. Soc. London Ser. A 262 (1961), 455--475.
\bibitem{Mih} K. A. Mihailova, The occurrence problem for direct products of groups, Mat. Sb. (N.S.) 70 (1966), 241--251. See also \href{https://arxiv.org/abs/0810.0690}{O. Bogopolski and E. Ventura, a presentation of Mihailova's subgroup}.
\bibitem{Serre} J.-P. Serre, \emph{Trees}, Springer, Ch.~II, \S1, the tree of $\mathrm{SL}_2$ over a local field.
\end{thebibliography}
\end{document}